\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=158mm,hcentering,top=28mm,bottom=29mm,headsep=6mm]{geometry}
\usepackage{amssymb,booktabs,tikz}
\usepackage{microtype}
\usepackage{hyperref}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{inkblue}{RGB}{22,74,107}
\definecolor{linegray}{RGB}{70,76,81}
\hypersetup{
  colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={A Dichotomy for Query Pricing with Multi-Attribute Selections},pdfauthor={Yutong Zhang},
  pdfsubject={Database theory and computational complexity},
  pdfkeywords={Conjunctive queries, view determinacy, query pricing, data complexity, minimum cuts},
  pdflang={en-US},bookmarksnumbered=true
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Price}{\mathsf{Price}}
\newcommand{\NP}{\mathsf{NP}}

\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\WW}{\mathsf{W}[2]}
\newcommand{\R}{\mathbb R}
\newcommand{\Dom}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\U}{\mathcal U}
\newcommand{\stable}{\operatorname{STAB}}
\newcommand{\xc}{\operatorname{xc}}
\newcommand{\hypo}{\mathcal H}
\newcommand{\ind}{\mathbf{1}}

\title[Query Pricing with Multi-Attribute Selections]{A Dichotomy for Query Pricing\\ with Multi-Attribute Selections}
\author[Y. Zhang]{Yutong Zhang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\email{\href{mailto:yutongzhang@stu.scu.edu.cn}{yutongzhang@stu.scu.edu.cn}}

\urladdr{\href{https://orcid.org/0009-0000-1220-0702}{0009-0000-1220-0702}}

\begin{document}
\begin{abstract}
Which selections determine a query answer at minimum cost? We resolve the multi-selection conjecture of Koutris et al.\ for fixed self-join-free conjunctive queries over positive-arity relations. Pricing is polynomial-time computable if each component returns all its variables or none, each atom contains at most two distinct variables, and the two-variable atoms form disjoint paths, counting parallel edges separately. Otherwise the budget problem is NP-complete even when selections fix at most two attributes. For full path queries, a minimum cut certifies both present and absent answers. The same classification governs the existence of polynomial-size linear extended formulations for the price hypograph.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A buyer wants to know which pairs occur in both of two tables. The seller quotes prices for rows, columns and individual cells. Consider a pair $(a,d)$ absent from the intersection. If it occurs in the first table, the buyer must establish its absence from the second. If it occurs in neither, either table will do. A single row purchase can settle many such choices at once.

Compare the two queries
\[
 Q_1(x,y)=R(x,y)
 \qquad\text{and}\qquad
 Q_2(x,y)=R(x,y)\land S(x,y).
\]
Both have two output variables and no quantifiers. To determine $Q_1$, the buyer must observe every possible cell of $R$, a problem solvable by a minimum cut. For $Q_2$, the choices between tables suffice to encode Vertex Cover on arbitrary graphs. Even on instances with $Q_2(D)=\varnothing$, deciding whether a given budget suffices is $\NP$-complete. The two queries have the same simple graph on variables. The distinction lies in the two occurrences of the pair $\{x,y\}$ in different atoms.

Koutris, Upadhyaya, Balazinska, Howe and Suciu~\cite{pods,pricing} defined the price of an answer at a database $D$ by \emph{instance-based determinacy}. A set of purchased views determines the answer if every database with the same view results as $D$ gives the same answer. A selection fixes specified attributes of one relation to constants and returns all matching tuples. A purchase reveals the absence of matching tuples as well as their presence. The price is the minimum total cost of a determining set.

For single-attribute selections, Koutris et al.~\cite[Theorem~5.25]{pricing} classified the data complexity of pricing each fixed conjunctive query without self-joins. Their conjecture in Section~6.3, p.~43:39, asks for a dichotomy when a selection may fix several attributes at once. We give a syntactic test for this setting. It applies unchanged for every bound of at least two on the number of selected attributes.

\subsection{The classification}

A conjunctive query is \emph{self-join-free} if its atoms have distinct relation symbols. Call a variable \emph{free} if it occurs in the output tuple, and \emph{bound} otherwise. Connect variables that occur together in an atom. Each connected component inherits its atoms and its free variables. A component is \emph{full} if every variable is free, \emph{Boolean} if none is free, and \emph{mixed} otherwise. Treat an atom with no variables as a separate Boolean component.

Count distinct variables within each atom. For example, $R(x,c,y,x)$ contributes two variables when $c$ is a constant. If no atom has more than two variables, draw one undirected edge for each two-variable atom, retaining parallel edges and all vertices. Two parallel edges form a cycle. A single vertex is a path. Write $\Price_b(Q)$ for the decision problem asking whether the price of $Q$ is at most the input budget when each view fixes between one and $b$ positions. Section~\ref{sec:model} specifies the input.

\begin{theorem}\label{thm:main}
Fix a self-join-free conjunctive query $Q$ over relations of positive arity and let $b\ge 2$. Consider the following conditions.
\begin{enumerate}
\item Every component is full or Boolean.
\item Every atom contains at most two distinct variables.
\item The multigraph of two-variable atoms is a disjoint union of paths.
\end{enumerate}
If all three conditions hold, one can compute the price and, when it is finite, a cheapest determining set in polynomial time. Otherwise $\Price_b(Q)$ is $\NP$-complete. Hardness holds on consistent partial price lists with selections fixing at most two positions, both for prices in $\{0,1\}$ and for strictly positive integer prices.
\end{theorem}

The test takes linear time in the size of a query with indexed variables. Scan the atoms to count distinct variables, retaining every variable that occurs in just one atom. Once condition~2 holds, a graph traversal checks the degrees, detects cycles including parallel edges, and counts free and bound variables in each component. The complexity classes in Theorem~\ref{thm:main} concern the subsequent pricing problem with the query fixed.

For example, $R(x,y)\land U(y)\land S(y,z)$ passes the test with output $(x,y,z)$ or with Boolean output. Returning only $(x,z)$ makes the component mixed. Adding a second atom on $\{x,y\}$ makes the full query hard. A single atom $R(x,y,z)$ also gives hardness, even if the seller offers no individual triple.

\paragraph*{Why a cut works on a path}
A valuation assigns values to all the variables. For a full query, a true valuation must have all its facts observed. For a false valuation the buyer must observe at least one missing fact. The difficulty is that the same purchase can serve both purposes. We construct a layered graph in which an unobserved fact can be traversed by a path of test arcs, while a present fact always has a bypass. Starting the graph at the first layer would let a true valuation use only bypasses. Instead, the source can enter just after any true prefix, and the first step must test a fact. A surviving path then witnesses exactly one of the two ways determinacy can fail.

\paragraph*{Why two positions suffice for hardness}
Partial projection permits a choice of witnesses for each output and directly expresses Set Cover. For the other three failures we use empty answers. In a ternary relation a free pair selection can exclude every triple containing a given pair. In a binary relation it can exclude a single cell. We arrange the remaining possible witnesses so that each can be ruled out by either of exactly two views. The resulting clauses are the edges of a graph obtained by subdividing every edge of an arbitrary input graph twice or four times. Section~\ref{sec:hard} proves an exact identity for the minimum cost, including nonuniform prices.

\paragraph*{Three consequences}
The same test characterizes when polynomially many linear constraints with auxiliary real variables suffice to express all lower bounds on the price. The lower bound holds even for descriptions required to work only on strictly positive consistent prices (Section~\ref{sec:poly}). If free views are allowed and each other view costs one, a mixed component alone separates fixed-parameter tractability from $\WW$-completeness for the purchase budget (Section~\ref{sec:param}). Finally, verifying that no listed view admits a cheaper purchase is polynomial up to relation arity three and $\coNP$-complete from arity four onward (Section~\ref{sec:menu}).

\subsection{Relation to earlier results}\label{sec:related}

\paragraph*{Multi-attribute selections}
The conference paper~\cite[Section~4]{pods} describes a modification of the chain algorithm and a hard ternary example. The journal article~\cite[Propositions~6.3--6.5]{pricing} proves hardness for a ternary relation when triples are available and for a full three-arm star when pairs are available. It also gives a change of arc capacities for chains. Our ternary construction uses only pairs and single positions. Our star construction gives an exact weighted vertex cover identity for both full and Boolean heads. The cycle reduction rules out every length, starting with $Q_2$. These cases explain both changes to the single-attribute classification. Removing variables that occur only once would lose the three arms of the star, and the budget problem becomes $\NP$-complete even for bare cycles.

The order of the atoms matters in interpreting the chain construction of~\cite[Sections~5.5 and 6.3]{pricing}. Requiring only that consecutive atoms share one variable, as in the wording of Definition~5.23 there, would admit the order $S(x,y),R(x),T(x,y)$. The variable $y$ disappears and reappears. This is the query $H_2$ of their Theorem~5.35, already hard with single-attribute selections. Condition~3 above specifies the underlying path directly. In our order all occurrences of a variable occupy a single interval of layers.

\paragraph*{View determinacy}
Nash, Segoufin and Vianu~\cite{nash} distinguish semantic determinacy from the existence of a rewriting in a specified language. Global determinacy compares every pair of databases agreeing on the views. For conjunctive queries it is undecidable over unrestricted databases~\cite{gm15} and over finite databases~\cite{gm16}. G{\l}uch, Marcinkowski and Ostropolski-Nalewaja~\cite{gmo18} establish undecidability for regular path queries. Here one database and the finite sets of possible column values are given. For instance, observing $R(a)$ to be present determines $\exists x\,R(x)$ at that database. The same view fails to determine the query globally, since $\varnothing$ and $\{R(b)\}$ agree on the view for $b\ne a$.

Calvanese et al.~\cite[Theorem~4.3]{cglv00} reduce testing whether a pair is absent from the certain answers of a regular path query to constraint satisfaction. Under their sound-view assumption an unreported pair may still be present. In our model an omitted tuple in a purchased selection is known to be absent. Benedikt et al.~\cite[Definition~2]{bbcp16} study positive and negative implication from visible relations under constraints. Here the buyer must establish membership or nonmembership for each candidate tuple using the same purchases for all tuples. Without integrity constraints, two extremal databases suffice to check the whole set.

\paragraph*{Other optimization problems on queries}
QueryMarket~\cite[Section~4.2]{market} incorporates multi-attribute selections into an integer program. Section~\ref{sec:poly} asks when continuous variables alone suffice for a polynomial-size formulation valid across price vectors. The weighted cover construction of Deep and Koutris~\cite[Lemma~13 and the discussion following it]{deep} covers alternative databases that change the answer. There may be exponentially many such databases. We work with assignments to the variables of one fixed query, of which there are polynomially many. Wu et al.~\cite{wu} study the value of information to a buyer with a decision problem. Our input consists of posted prices and requires no distribution over databases.

Resilience asks how many tuples must be deleted to falsify a true Boolean query~\cite[Definition~2 and Theorem~25]{resilience}. For $\exists x,y\,(R(x,y)\land S(x,y))$ with all tuples deletable, resilience is simply the number of common pairs. Each common pair requires a separate deletion. Pricing this query is hard even when the intersection is empty, since a single observation may exclude many potential common pairs. Structural classifications of conjunctive query evaluation, such as that of Chen and M{\"u}ller~\cite{cm14}, study homomorphisms with a varying query structure. Here the query stays fixed and the parameter in Section~\ref{sec:param} counts paid observations.

\section{What a set of selections determines}\label{sec:model}

Fix a finite relational schema and a query
\[
 Q(\bar x)=\exists\bar y\,\bigwedge_{i=1}^m R_i(\bar t_i)
\]
with distinct relation symbols. The terms are variables or constants, and each variable occurs in the body. A variable may occupy several positions in an atom. We use set semantics. The head may repeat variables or list them in any order. The two Boolean answers are $\{()\}$ and $\varnothing$.

\subsection{Columns, prices and the decision problem}

Each position $j$ of a relation $R$ has an explicitly listed finite set of values $C_{R,j}$, called its column. The set of potential facts is
\[
 \U=\bigcup_R\{R(a_1,\ldots,a_{\operatorname{arity}(R)}):
                  a_j\in C_{R,j}\text{ for every }j\}.
\]
An instance is any $D\subseteq\U$. The column sets stay fixed when the instance changes. In particular, a value need not occur in $D$ to occur in an alternative instance.

A view $v$ on $R$ specifies a nonempty set $I$ of positions and a value $c_j\in C_{R,j}$ for each $j\in I$. It has \emph{footprint} $F_v$ and result $v(D)$ given by
\[
 F_v=\{R(\bar a)\in\U:a_j=c_j\text{ for all }j\in I\},
 \qquad v(D)=D\cap F_v .
\]
For example, $R[2=d]$ returns the entire column with second coordinate $d$ in a binary table. A menu $\M$ is a set of available views, each with $|I|\le b$ and price $p_v\ge0$. No unlisted view is available for direct purchase. For $B\subseteq\M$ write $F(B)=\bigcup_{v\in B}F_v$. The notation $B\Vdash_D Q$ means that $B$ is a \emph{support} of $Q$ at $D$. Formally,
\begin{equation}\label{eq:det}
 B\Vdash_D Q
 \quad\Longleftrightarrow\quad
 \forall D'\subseteq\U\quad
 \bigl[D'\cap F(B)=D\cap F(B)\ \Longrightarrow\ Q(D')=Q(D)\bigr].
\end{equation}
Equality on the union is equivalent to equality of every purchased result. The price and the budget decision are
\begin{equation}\label{eq:price}
 P_Q(p)=\min_{B\subseteq\M:\,B\Vdash_D Q}\ \sum_{v\in B}p_v,
 \qquad
 \Price_b(Q)\ \text{asks whether}\ P_Q(p)\le K .
\end{equation}
We use $\min\varnothing=+\infty$. The input comprises the columns, $D$, $\M$, the price vector and the budget $K$. Prices and the budget are binary-encoded nonnegative rationals. Optimization identities also hold for nonnegative real prices.

These conventions follow the partial price function of~\cite[Sections~5.1 and 6.3]{pricing}. A menu is \emph{consistent} if $P_v(p)=p_v$ for each $v\in\M$~\cite[Theorem~2.13]{pricing}. Buying $v$ itself always gives $P_v(p)\le p_v$. The decision problem~\eqref{eq:price} is defined on all menus. Consistency is a property of the hard instances in Theorem~\ref{thm:main} and a separate decision problem in Section~\ref{sec:menu}.

\subsection{Positive and negative answers}

\begin{lemma}\label{lem:sand}
The least and greatest databases agreeing with $B$ are
\[
 D^-_B=D\cap F(B),\qquad D^+_B=D\cup(\U\setminus F(B)).
\]
For a monotone query $Q$, $B\Vdash_D Q$ if and only if $Q(D^-_B)=Q(D^+_B)$. For a selection $v$, $B\Vdash_D v$ if and only if $F_v\subseteq F(B)$.
\end{lemma}
\begin{proof}
An agreeing database contains every observed present fact and omits every observed absent fact. All other facts can be chosen independently, so the agreeing databases are exactly the interval $D^-_B\subseteq D'\subseteq D^+_B$. Monotonicity means that inclusion of databases implies inclusion of results. Equality at both ends therefore gives equality throughout, including at $D$. Conversely, both ends are agreeing databases. For a selection the two results differ precisely on the facts of $F_v\setminus F(B)$.
\end{proof}

This extends the extremal database test of~\cite[Theorem~5.6]{pricing} to arbitrary selection footprints. Each conjunctive query is monotone, since adding facts preserves every satisfying assignment. Fixed arities make $|\U|$ polynomial in the input length. For fixed $Q$, the number of assignments is polynomial as well. Guessing $B$, summing its prices and evaluating $Q$ at both ends proves $\Price_b(Q)\in\NP$.

Let $\Dom_x$ be the intersection of the columns in which $x$ occurs. If a constant lies outside its column or some $\Dom_x$ is empty, $Q$ is identically empty and costs zero. Otherwise a valuation $\theta$ chooses one value in $\Dom_x$ for each variable $x$ and leaves constants unchanged. Define
\[
 A_\theta=\{R_i(\theta\bar t_i):1\le i\le m\},\qquad
 N_\theta=A_\theta\setminus D,\qquad h_\theta=\theta\bar x.
\]
Thus $A_\theta$ is the set of required facts, $N_\theta$ its missing facts and $h_\theta$ the proposed output tuple. A valuation is true if $N_\theta=\varnothing$. In that case we call it a witness for $h_\theta$. Write $L(f)=\{v\in\M:f\in F_v\}$ for the views that observe a fact $f$. The two requirements on $B$ are
\begin{align}
 &\forall a\in Q(D)\ \exists\theta\quad
 h_\theta=a,\quad N_\theta=\varnothing,\quad A_\theta\subseteq F(B),\label{eq:pos}\\
 &\forall\theta\ \text{with }h_\theta\notin Q(D)\qquad
 B\cap\bigcup_{f\in N_\theta}L(f)\ne\varnothing .\label{eq:neg}
\end{align}
Indeed, $a$ belongs to $Q(D^-_B)$ exactly when a true witness for $a$ has every fact observed. A valuation is true in $D^+_B$ exactly when $N_\theta\cap F(B)=\varnothing$. Applying Lemma~\ref{lem:sand} proves the equivalence of~\eqref{eq:det} with the conjunction of~\eqref{eq:pos} and~\eqref{eq:neg}.

For a full query the head uniquely identifies the valuation. For a Boolean query with empty answer, every valuation is subject to~\eqref{eq:neg}. In both cases a false valuation must have an observed missing fact. With projection, a false valuation whose head is already an answer requires no such observation. This is why the quantifier in~\eqref{eq:neg} ranges only over valuations with absent heads.

For instance, take $Q(x)=\exists y\,R(x,y)$ with $\Dom_x=\{a,b\}$, $\Dom_y=\{0,1\}$ and $D=\{R(a,0)\}$. Buying $R[y=0]$ establishes $a$ and excludes the witness $(b,0)$, but $(b,1)$ can still appear in $D^+_B$. Buying $R[x=b]$ as well settles the answer. The fact $R(a,1)$ remains unobserved and can change freely without changing $Q$.

\subsection{Independent components}

\begin{lemma}\label{lem:component}
Let $Q_i$ be the components with their inherited outputs. Use only the relations and views of $Q_i$ when computing $P_{Q_i}$. Then
\begin{equation}\label{eq:product}
 P_Q(p)=
 \begin{cases}
 \sum_i P_{Q_i}(p), & Q(D)\ne\varnothing,\\
 \min_{i:\,Q_i(D)=\varnothing}P_{Q_i}(p), & Q(D)=\varnothing .
 \end{cases}
\end{equation}
For a true Boolean component, using valuations and facts local to that component,
\begin{equation}\label{eq:bool}
 P_{Q_i}(p)=\min_{\theta:\,N_\theta=\varnothing}
                 \sum_{f\in A_\theta}\min_{v\in L(f)}p_v .
\end{equation}
\end{lemma}
\begin{proof}
Valuations of different components combine freely. Up to reordering and repeating coordinates, the answer is the Cartesian product of the component answers. If the product is nonempty, projection recovers each factor, including the true Boolean factors. A change to one factor can be made while leaving all other relations unchanged. A support must therefore determine each factor, and the union of supports of all factors suffices. Distinct relation symbols make the sets of purchased views disjoint, so the costs add.

If the product is empty, Lemma~\ref{lem:sand} requires precisely that the product remain empty in $D^+_B$. At least one component must then be empty in $D^+_B$, hence empty in $D$. The purchases on that component alone suffice. Conversely, preserving any one empty component preserves the empty product. This gives the minimum in~\eqref{eq:product}.

A true Boolean answer survives in $D^-_B$ if some true valuation has all its required facts observed. Each required fact belongs to a different relation. For that valuation, the cheapest views can be chosen independently, which proves~\eqref{eq:bool}.
\end{proof}

For a ground atom with possible fact $f$, either truth value costs $\min_{v\in L(f)}p_v$, since toggling an unobserved $f$ changes that atom. The empty conjunction has constant Boolean answer $\{()\}$ and costs zero.

\section{Pricing a path by a minimum cut}\label{sec:cut}

Consider a connected component satisfying Theorem~\ref{thm:main} with at least one variable. By Lemma~\ref{lem:component}, the remaining cases are full output and false Boolean output. We construct a directed graph for each of a constant number of choices. In each graph the buyer pays for cutting arcs, and each surviving source-to-sink path describes a violation of~\eqref{eq:pos} or~\eqref{eq:neg}.

\subsection{Which offers act on a layer?}

For an atom $R_i(\bar t_i)$ keep only its \emph{relevant facts}, those obtained by substituting a value from $\Dom_x$ for each distinct variable $x$. Intersect each footprint with the relevant facts of its relation. Equations~\eqref{eq:pos} and~\eqref{eq:neg} depend only on these intersections, so this step preserves all supports. In particular, it does not require that a purchased view contain only relevant facts.

Substitute the selected positions into the atom. The intersection is empty if a test conflicts with a constant, assigns two values to the same variable, or assigns a variable $x$ a value outside $\Dom_x$. A correct constant imposes no further test. For an atom with two distinct variables, an offer can therefore observe the entire relevant table, one row, one column, one cell, or nothing. For a one-variable atom the possibilities are the whole table, a singleton, or nothing. For example, in $R(x,c,y,x)$, selecting positions $1$ and $4$ at the same value $a\in\Dom_x$ fixes a row, while selecting position $2$ at $c$ reveals the whole relevant table.

Discard empty intersections. Classify the others by the variables fixed, even when singleton domains make two classes observe the same facts. Assign each offer to exactly one class with specified values. Keep the least price in each class and a view attaining it. An unavailable class has price $+\infty$. This replacement preserves the optimum, since one purchase in a class suffices for every fact observed by that class.

Enumerate the set $J$ of atoms for which a whole-table view is purchased. Skip a choice if some required view is unavailable. Pay the least whole-table price for each atom in $J$ and exclude all other whole-table purchases. No further purchase on an atom in $J$ is necessary. Every support can be put into one of these forms without increasing its cost. There are at most $2^m$ choices, with $m$ fixed.

\subsection{The directed graph}

Traverse the variable path from one endpoint to the other. At each vertex process all one-variable atoms there before taking the edge to the next vertex. For an isolated vertex process just its one-variable atoms. Number the resulting layers $1,\ldots,\ell$ and write $x_0,\ldots,x_\ell$ for the variables at their boundaries. A one-variable layer has $x_{i-1}=x_i$. Otherwise the two variables occur in the order of the traversal, independently of their positions in the relation. Each variable appears in a contiguous interval of boundaries.

A transition in layer $i$ goes from input $a\in\Dom_{x_{i-1}}$ to output $d\in\Dom_{x_i}$. Use all pairs $(a,d)$ for a two-variable layer and just $(a,a)$ for a one-variable layer. Each transition specifies one relevant fact. It is \emph{true} if that fact belongs to $D$. Define the possible ends of true prefixes by
\[
 T_0=\Dom_{x_0},\qquad
 T_i=\{d:\exists a\in T_{i-1}\text{ with a true transition }(a,d)
                   \text{ in layer }i\}.
\]
Contiguity of the boundary occurrences implies by induction that $d\in T_i$ exactly when a valuation of the first $i$ layers makes them all true and ends at $d$. Such a prefix and any suffix starting at $d$ agree on the only variable they can share.

Create a vertex $(i,d)$ for every boundary $i$ and $d\in\Dom_{x_i}$, a source $s$, and a sink $t$. An arc of infinite capacity cannot be cut at finite cost. In a two-variable layer, the route through the tests for $(a,d)$ is
\[
 (i-1,a)\xrightarrow{\infty} e_{i,a}
 \xrightarrow{\text{row }a} r_{i,a}
 \xrightarrow{\text{cell }(a,d)} c_{i,d}
 \xrightarrow{\text{column }d} (i,d).
\]
The last three arcs are \emph{test arcs} with the corresponding least prices as capacities. There is one row arc for $a$ shared by all choices of $d$, one cell arc per pair, and one column arc for $d$ shared by all choices of $a$. In a one-variable layer use $(i-1,a)\to e_{i,a}$ of infinite capacity and a singleton test arc $e_{i,a}\to(i,a)$. In a layer from $J$, give each cell or singleton arc capacity zero and each row and column arc infinite capacity. Cutting the zero arcs represents observations already paid for.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
  boundary/.style={draw=linegray,rounded corners=1.5pt,inner sep=4pt},
  state/.style={circle,draw=inkblue,fill=inkblue!5,inner sep=1.7pt,minimum size=7.5mm},
  fixed/.style={->,draw=linegray,line width=.6pt},
  test/.style={->,draw=inkblue,line width=1.05pt}]
\node[boundary] (left) at (0,0) {$(i-1,a)$};
\node[state] (entry) at (2.45,0) {$e_{i,a}$};
\node[state] (row) at (5.0,0) {$r_{i,a}$};
\node[state] (col) at (7.65,0) {$c_{i,d}$};
\node[boundary] (right) at (10.35,0) {$(i,d)$};
\node[boundary] (source) at (2.45,1.08) {$s$};
\draw[fixed] (left) -- node[above] {$\infty$} (entry);
\draw[fixed] (source) -- node[right] {if $a\in T_{i-1}$} (entry);
\draw[test] (entry) -- node[above,text=inkblue] {row $a$} (row);
\draw[test] (row) -- node[above,text=inkblue] {cell $(a,d)$} (col);
\draw[test] (col) -- node[above,text=inkblue] {column $d$} (right);
\draw[fixed,dashed,rounded corners=3pt] (left.south) -- (0,-.85)
  -- node[below] {bypass if the fact is present} (10.35,-.85) -- (right.south);
\end{tikzpicture}
\caption{One transition of a two-variable layer. The three thick arcs charge for observations. The dashed arc is available precisely for a present fact. Entry from $s$ comes after the bypass branches off, so the first transition must use its test arcs.}\label{fig:cut}
\end{figure}

Add three kinds of infinite-capacity arcs. For every true transition add a direct \emph{bypass} $(i-1,a)\to(i,d)$. For each $a\in T_{i-1}$ add $s\to e_{i,a}$, in every layer $i$. Finally add $(\ell,d)\to t$ for all final values. Figure~\ref{fig:cut} shows the two different entry points. If the source entered a boundary vertex, a true valuation could reach the sink on bypasses alone, even after the buyer observed every fact.

\subsection{Why the cut certifies the answer}

\begin{lemma}\label{lem:cut}
For a fixed feasible choice of $J$, the minimum additional cost is the minimum $s$--$t$ cut capacity, with value $+\infty$ if no finite cut exists.
\end{lemma}
\begin{proof}
Use the least-price representatives and delete the test arcs for the purchased views. Also delete the prepaid cell and singleton arcs. For any transition, its route through the tests survives precisely when its fact is unobserved. Indeed, for a pair outside $J$, the row, cell and column exhaust the allowed classes in this branch. A one-variable transition outside $J$ has only its singleton test. Inside $J$ every transition loses its test route. A bypass survives exactly when the transition is true, independently of the purchases.

Suppose an $s$--$t$ path survives. Its first arc enters $e_{i,a}$ with $a\in T_{i-1}$. Complete the path on the left by a true prefix ending at $a$. Each traversal of a two-variable layer chooses a unique input and output, since a test route must use the cell arc between the corresponding row and column vertices. A singleton traversal preserves its value. Contiguity now gives one valuation $\theta$ of the entire component.

If $N_\theta\ne\varnothing$, every missing fact is in the suffix starting at layer $i$ and has no bypass. All its test arcs survived, so $N_\theta\cap F(B)=\varnothing$. The head is absent because either it identifies $\theta$ uniquely or the answer is empty. This violates~\eqref{eq:neg}. If $N_\theta=\varnothing$, we must be in the full case. The first transition used its tests, so one required fact of this true valuation was unobserved. No other valuation gives $h_\theta$, violating~\eqref{eq:pos}.

Conversely, suppose~\eqref{eq:neg} fails for a valuation. Enter from $s$ at its first missing fact. All earlier transitions are true, hence the source arc exists. Use surviving tests on every missing fact and bypasses on all later present facts. This reaches $t$. If~\eqref{eq:pos} fails, the component is full and a true valuation has an unobserved fact. Enter at that fact, use its tests, and bypass the rest. Again the prefix is true and the path reaches $t$.

Consequently a purchase suffices exactly when the deletions disconnect $s$ from $t$. After a disconnection the arcs leaving the vertices still reachable from $s$ form a cut of capacity at most the cost paid. In the other direction, buy the representative of every finite cut arc except the prepaid arcs. Each paid view labels only one arc. These purchases and the prepaid deletions remove the whole cut, giving a support whose additional cost equals the cut capacity. The two implications also show that a finite support exists exactly when a finite cut exists.
\end{proof}

For computation replace infinity by $1+\sum_{v\in\M}p_v$. Any cut using only finite capacities has smaller cost because each view is charged at most once. Reject a branch if its minimum cut reaches the replacement value. With maximum column size $d$, a layer uses $O(d)$ vertices and $O(d^2)$ arcs. The Edmonds--Karp algorithm~\cite{ek} finds a minimum cut in polynomially many arithmetic operations. Multiplication by the product of the input denominators gives integer capacities of polynomial bit length. Add the prepaid cost to each feasible cut, take the least such value, and combine components by~\eqref{eq:product}. The chosen cuts, Boolean witnesses and representative views recover a minimum-cost support.

\section{Four obstructions to tractability}\label{sec:hard}

We reduce from Vertex Cover~\cite{karp}. A vertex cover contains at least one endpoint of every edge. Let $G=(V,E)$ be a simple undirected graph with at least one edge. Delete isolated vertices and orient every edge once to distinguish its endpoints. Write $q=|E|$. For nonnegative vertex weights $w$, let $\tau_G(w)$ denote the minimum weight of a vertex cover, and write $\tau(G)$ for the minimum cardinality. We use weights to derive a lower bound on the size of linear formulations in Section~\ref{sec:poly}. Unit weights suffice for $\NP$-hardness.

\subsection{The cost of subdividing edges}\label{sec:sub}

For $j\ge0$, obtain $G_j$ by replacing each edge $u\to v$ by a path from $u$ to $v$ with $2j$ new internal vertices, private to that edge. The original vertices have weights $w$ and every internal vertex has weight $M$. Write $\tau_{G_j}(w,M)$ for the resulting optimum.

\begin{lemma}\label{lem:sub}
If $M\ge\max_{v\in V}w_v$, then $\tau_{G_j}(w,M)=jqM+\tau_G(w)$.
\end{lemma}
\begin{proof}
For $j=0$ the two graphs coincide. Let $j\ge1$ and fix the set $S\subseteq V$ of chosen original vertices. Number the internal vertices of one path $1,\ldots,2j$ in order from $u$. Its disjoint edges $(1,2),(3,4),\ldots,(2j-1,2j)$ require at least $j$ internal vertices. If $u\in S$, the even vertices suffice. If $v\in S$, the odd vertices suffice. When neither endpoint is chosen, vertices $1$ and $2j$ are forced, and $(2,3),(4,5),\ldots,(2j-2,2j-1)$ require another $j-1$. Choosing $1$ and all even vertices attains the bound $j+1$.

The paths have disjoint interiors. Thus the minimum weight conditional on $S$ is
\[
 jqM+\sum_{v\in S}w_v+M\,|\{uv\in E:u,v\notin S\}|.
\]
Add one endpoint of each uncovered edge to $S$. The resulting cover of $G$ has weight at most the last two terms, since each addition costs at most $M$. Conversely a minimum-weight cover of $G$ incurs zero penalty. Minimizing over $S$ proves the identity.
\end{proof}

In each reduction we include all designated free views in the purchase. Call the remaining views \emph{vertex views}, since they correspond one-to-one to vertices of $G_j$. A clause $a\lor b$ means that we must buy the view for at least one endpoint. Table~\ref{tab:cases} lists the graphs whose edge clauses we realize. The last three reductions in the table give empty answers. This lets us use the very same instances for full and Boolean output.

\begin{table}[htb]
\caption{The four reductions. With unit prices on vertex views, the last column gives the price of the entire query. Other atoms are handled as in Section~\ref{sec:embed}.}\label{tab:cases}
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llcl@{}}
\toprule
Failure & Atoms used in the reduction & Graph & Price\\
\midrule
Mixed component & $\exists y\,R(x,y)$ & $G_0$ & $\tau(G)$\\
Three distinct variables & $R(x,y,z)$ & $G_1$ & $q+\tau(G)$\\
Three distinct neighbors & $R_1(z,x_1),R_2(z,x_2),R_3(z,x_3)$ & $G_1$ & $q+\tau(G)$\\
Cycle, including length two & $R(x,y),S(x,y)$ after identifying values & $G_2$ & $2q+\tau(G)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Embedding a reduction in the given query}\label{sec:embed}

The relations in Table~\ref{tab:cases} denote selected atoms of $Q$. We specify a domain for each variable used in the construction. Give every occurrence of that variable the same column, each unused variable a singleton domain, and every constant position the singleton containing its constant. Use one representative position for each variable in each selected atom. Encode a tuple by repeating each value in all its positions and filling the remaining positions with their prescribed values. This is a bijection from the displayed tuples to relevant facts. Offer views only on representative positions of the displayed variables in these atoms. Intersecting a view with the relevant facts gives precisely its displayed selection.

Fill every other atom with all relevant facts unless we prescribe an equality relation below. Reveal each such relation for free by offering every selection on a single fixed position. These views partition the potential facts of that relation, so the lower and upper databases agree there. Positive arity guarantees the required position exists. Distinct relation symbols ensure that these free purchases reveal nothing in the selected atoms.

In the absence of equality atoms, every valuation of the displayed variables extends uniquely to the remaining variables by their singleton values. All additional atoms are then true in both extremal databases. On the equality path used for cycles, extension is possible exactly for equal endpoint values and is then unique. Thus in each empty-answer reduction the possible witnesses in $D^+_B$ are exactly the displayed ones with these extensions. This remains true when extra atoms join two of the displayed variables. In the mixed case we verify the head tuples separately.

\subsection{A component with both free and bound variables}\label{sec:mixed}

Follow a path in the variable graph from a free to a bound variable. The first change of type occurs in an atom containing a free variable $x$ and a bound variable $y$. We give a reduction from Set Cover that will also preserve the parameter in Section~\ref{sec:param}.

Take a nonempty universe $U$ and nonempty sets $(S_i)_{i\in I}$ with union $U$. Use $U$ for $x$ and $I$ for $y$. In the chosen atom, denoted $R$, put
\[
 R(a,i)\in D\quad\Longleftrightarrow\quad a\in S_i .
\]
Offer exactly the selections fixing $y=i$ in $R$, at prices $p_i$. All other variables have singleton domains. Let $h(a)$ be the head tuple for $x=a$. Different $a$ give distinct tuples because $x$ is free. Every possible head occurs in $Q(D)$ by the union assumption. Thus no alternative database can add an answer. With indices $J'\subseteq I$ purchased, the lower database gives
\[
 h(a)\in Q(D^-_B)\quad\Longleftrightarrow\quad
                \exists i\in J'\quad a\in S_i .
\]
Indeed, a witness must use one observed incidence in row $a$, and each such incidence extends to a witness by Section~\ref{sec:embed}. Hence
\begin{equation}\label{eq:set}
 P_Q(p)=\min\left\{\sum_{i\in J'}p_i:J'\subseteq I,\ \bigcup_{i\in J'}S_i=U\right\}.
\end{equation}
For Vertex Cover use universe $E$ and one set of incident edges per vertex. The requirement for $uv$ is exactly $u\lor v$. This reduction uses only single-attribute selections.

\subsection{An atom with three distinct variables}\label{sec:wide}

Choose three variables $x,y,z$ in the atom and use singleton domains for its other variables. To enforce edge clauses without offering individual triples, we construct a tripartite graph whose triangles encode the edges that must be covered.

First take $H=G_1$. Its parts are the original vertices and, respectively, the first and second internal vertices on the paths $u,b_e,c_e,v$ for $e:u\to v$. Every edge of $H$ crosses parts. A triangle would have to contain $b_e,c_e$ for some $e$ and a common original neighbor of both. Their original neighbors are $u$ and $v$, which are distinct.

For each edge $f=ab$ of $H$, add one new vertex $d_f$ in the third part and join it only to $a$ and $b$. Write $J$ for this graph, with parts $X,Y,Z$. Its triangles are exactly
\begin{equation}\label{eq:tri}
 \{\{a,b,d_f\}: f=ab\in E(H)\}.
\end{equation}
Each listed triple is a triangle. Every triangle must use a new vertex since $H$ has none, and the two neighbors of that new vertex are forced.

Use $X,Y,Z$ as the columns for $x,y,z$ and take the chosen relation empty. For each pair of vertices in different parts that are nonadjacent in $J$, offer the corresponding two-position selection for free. For each vertex of $H$ offer the selection fixing that vertex in its own part. There are no single-position views for the new vertices $d_f$.

A triple avoids the free views exactly when all three pairs are edges of $J$. By~\eqref{eq:tri}, the only remaining triples are those encoding $f=ab$. Each is an absent fact observed by exactly the vertex views for $a$ and $b$. Condition~\eqref{eq:neg} therefore amounts to all clauses $a\lor b$ of $H$. In particular, no purchase has to fix a triple.

\subsection{Three neighbors of one variable}\label{sec:star}

Let $z$ have distinct neighbors $x_1,x_2,x_3$ in the multigraph. Write $R_i(z,x_i)$ for the three atoms, ordering positions by their roles. Use the tripartition $V_1,V_2,V_3$ of $H=G_1$ above, before adding any triangle vertices. Let $z$ range over $E(H)$ and $x_i$ over $V_i$. Offer the column selection for each vertex in its own relation.

For an edge $f=ab$ with $a\in V_i$, $b\in V_j$, let $k$ be the remaining part index. Make row $f$ empty in $R_i$ and $R_j$, and full in $R_k$. Offer every cell of the three rows for free except
\[
                  R_i(f,a)\qquad\text{and}\qquad R_j(f,b).
\]
No row has a true witness. After the free observations, any witness in row $f$ of $D^+_B$ must choose $a$ and $b$. Every value of $V_k$ completes this choice, and $V_k$ is nonempty since the original graph has an edge. If neither endpoint view is bought, both missing facts can be added simultaneously. If at least one is bought, its absence prevents every completion. Thus the clause for row $f$ is exactly $a\lor b$. This proves the third row of Table~\ref{tab:cases}.

\subsection{Parallel edges and longer cycles}\label{sec:cycle}

We first handle $R(x,y)\land S(x,y)$. We need each original vertex to have one view that can be used at either end of many edges. We give it a row in $R$. For an edge $u\to v$, five exceptional cells will connect these two row views by an odd path of clauses. The four internal views belong only to that edge.

Use a row for each vertex in $V$, a new row $r_e$ for each edge $e$, and one additional row $h$. These labels are all distinct. Use $2q$ distinct columns, two per edge. For $e:u\to v$, call its columns $c_e,d_e$. Use the row and column offers
\[
 \begin{aligned}
 A_v&=R[x=v] &&(v\in V),\\
 B_e&=S[y=c_e], & C_e&=S[x=r_e],\\
 D_e&=S[y=d_e], & E_e&=R[y=d_e] &&(e\in E).
 \end{aligned}
\]
Here $R[x=v]$ means the selection fixing the representative position of $x$ to $v$. For each $e:u\to v$ put the five cells of Table~\ref{tab:cycle} in the two tables with the indicated truth values. Do not offer these cells individually. At every other cell set both facts absent and offer both cell selections for free.

\begin{table}[htb]
\caption{The five cells for $e:u\to v$. A one denotes a present fact. The last column lists precisely the views capable of certifying that the pair is absent from the intersection.}\label{tab:cycle}
\centering
\begin{tabular}{@{}lcccl@{}}
\toprule
Cell & $R$ & $S$ & Missing facts & Required disjunction\\
\midrule
$(u,c_e)$   & 0 & 0 & $R,S$ & $A_u\lor B_e$\\
$(r_e,c_e)$ & 1 & 0 & $S$   & $B_e\lor C_e$\\
$(r_e,d_e)$ & 1 & 0 & $S$   & $C_e\lor D_e$\\
$(h,d_e)$   & 0 & 0 & $R,S$ & $D_e\lor E_e$\\
$(v,d_e)$   & 0 & 1 & $R$   & $E_e\lor A_v$\\
\bottomrule
\end{tabular}
\end{table}

Every cell lacks at least one fact, so the answer is empty. In the first cell only the row of $u$ in $R$ and the column of $c_e$ in $S$ can observe a missing fact. The next two cells require an observation in $S$. In particular, buying $E_e$ observes a \emph{present} fact at $(r_e,d_e)$ and cannot exclude that pair. In row $h$ there is no row offer in either table, leaving the two columns at $d_e$. Finally, at $(v,d_e)$ only $R$ is missing, so the column $D_e$ in $S$ cannot help. This proves each disjunction in Table~\ref{tab:cycle} by~\eqref{eq:neg}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 endpoint/.style={draw=inkblue,fill=inkblue!9,rounded corners=1.6pt,
    minimum width=1cm,minimum height=.68cm,line width=.8pt},
 internal/.style={draw=linegray,circle,inner sep=1.9pt,minimum size=.75cm}]
\foreach \x/\name/\lab in {0/a/A_u,11/f/A_v}
   \node[endpoint] (\name) at (\x,0) {$\lab$};
\foreach \x/\name/\lab in {2.2/b/B_e,4.4/c/C_e,6.6/d/D_e,8.8/e/E_e}
   \node[internal] (\name) at (\x,0) {$\lab$};
\foreach \i/\j/\row/\col in {a/b/u/c_e,b/c/r_e/c_e,c/d/r_e/d_e,d/e/h/d_e,e/f/v/d_e}
   \draw[draw=inkblue,line width=.9pt] (\i) -- node[above=3pt,text=inkblue] {$(\row,\col)$} (\j);
\foreach \i/\txt in {a/{R\text{ row}},b/{S\text{ column}},c/{S\text{ row}},d/{S\text{ column}},e/{R\text{ column}},f/{R\text{ row}}}
   \node[below=3pt of \i,font=\footnotesize] {$\txt$};
\end{tikzpicture}
\caption{Each exceptional cell labels one edge of a path of purchases. Rectangles represent the original vertices and circles the four private vertices for $e$. A purchase covers every edge incident with its vertex.}\label{fig:cycle}
\end{figure}

The private columns prevent an exceptional cell from appearing in two edge constructions. The row $r_e$ has exceptional cells only in columns $c_e,d_e$. The only shared views in Figure~\ref{fig:cycle} are therefore the original row views $A_v$. Taking all edges together gives exactly $G_2$.

Now choose a simple cycle of length at least three. Designate consecutive atoms on $(x,y)$ and $(y,z)$ as $R$ and $S$, representing the cells of $S$ in the order $(z,y)$. Give $z$ and all intermediate variables on the rest of the cycle the row domain of $x$. Make each remaining cycle atom the equality relation on its two variables and reveal it for free. A pair $(a,d)$ for $(x,y)$ can extend around the cycle only with $z=a$ and every intermediate variable equal to $a$. Conversely those values satisfy every equality. The two remaining facts are precisely $R(a,d)$ and $S(a,d)$ in the displayed order. Section~\ref{sec:embed} handles any chords, branches and additional one-variable atoms. This proves the last row of Table~\ref{tab:cases}.

\subsection{Consistency, positive prices and the budget}\label{sec:prices}

We record a property of the reductions that will also be used for the linear lower bound. Give the original vertex views prices $w_v\ge0$, the internal views price $M\ge\max_v w_v$, and every designated free view price zero. By the clause descriptions and Lemma~\ref{lem:sub}, for the corresponding $j$ in Table~\ref{tab:cases},
\begin{equation}\label{eq:transfer}
                         P_Q(p)=jqM+\tau_G(w).
\end{equation}

\begin{lemma}\label{lem:cons}
Every price vector just described is consistent. Every listed footprint in these constructions is nonempty.
\end{lemma}
\begin{proof}
All columns are nonempty and each listed selection uses values from those columns. A free view cannot be undercut. In the mixed construction the priced slices are pairwise disjoint, and there are no free views on their relation. Hence a cover of any such slice must include it.

For $j\ge1$, each vertex $a$ of $G_j$ has a neighbor $b$ that is internal. For an original vertex use any incident path. For an internal vertex use the other member of its consecutive pair $(1,2),(3,4),\ldots$ on that path. The price of $b$ is $M$, at least the price of $a$. Take a valuation giving the clause $a\lor b$. By the construction, the union of the lists $L(f)$ over its missing facts is precisely the two vertex views for $a,b$. In particular some missing fact observed by $a$ is unobserved by all views outside this pair. Any purchase omitting $a$ and covering its footprint must include $b$, if such a purchase exists. Lemma~\ref{lem:sand} rules out a cheaper support for $a$.
\end{proof}

Set $w_v=M=1$. The budget $k$ for Vertex Cover becomes $jq+k$. For strictly positive prices let $f$ count the free views. Give these price one and each vertex view price $f+1$. Any cover of a nonempty footprint costs at least one. By Lemma~\ref{lem:cons} no vertex footprint was covered by the free views, so every cover of it costs at least $f+1$. The new menu remains consistent. The new budget
\[
                       (f+1)(jq+k)+f
\]
permits at most $jq+k$ vertex purchases and permits adding all $f$ cheap purchases to any such choice. This proves equivalence in both directions.

Each column has $O(|V|+q)$ entries. With the query fixed, all tables and all the listed single and pair selections can be generated in polynomial time, including the free observations of the additional relations. The integer prices and budgets have polynomial encoding length.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:sand} gives membership in $\NP$. Lemmas~\ref{lem:component} and~\ref{lem:cut} give the polynomial algorithm if all conditions hold. Otherwise use Section~\ref{sec:mixed} for a mixed component or, if none exists, Section~\ref{sec:wide} for an atom containing at least three variables. In the remaining multigraph, any cycle is handled by Section~\ref{sec:cycle}. If it is acyclic but has a component that is not a path, some vertex has degree at least three. Its neighbors are distinct, so Section~\ref{sec:star} applies. The budget and consistency arguments above complete the reductions. Taking $b$ at least the maximum arity admits every selection of~\cite[Section~6.3]{pricing}, giving the conjectured dichotomy.
\end{proof}

\paragraph*{Nullary relations}
If nullary atoms are allowed, no view can observe their truth values. In their presence $Q(D^-_B)$ is always empty, while all nullary atoms hold in $D^+_B$. Delete them and existentially quantify every variable of the remaining body. If this Boolean query is true in $D$, no support exists. Otherwise the price is exactly the cost of keeping that Boolean query false. Thus only conditions~2 and~3 are needed for this variant. The three structural reductions have empty answers, so adding nullary atoms preserves their hardness.

\section{How large must an exact linear formulation be?}\label{sec:poly}

Suppose the data and the available views are fixed, but the seller can vary their prices. To ensure that no support costs less than a proposed amount $r$, the direct formulation compares $r$ with the cost of each support. Syrgkanis and Gehrke~\cite[Equation~(4) and LP~(12)]{sg} use minimum-cost supports to separate constraints of this kind. We ask when a single polynomial-size linear system can express all those inequalities at once.

Fix the columns, $D$ and $\M$. The nonnegative part of the hypograph of the price function is the polyhedron
\begin{equation}\label{eq:hypo}
 \hypo_Q=\left\{(p,r)\in\R_{\ge0}^{\M}\times\R_{\ge0}:
       r\le\sum_{v\in B}p_v\ \text{for each } B\Vdash_D Q\right\}.
\end{equation}
If there is no support, every $r\ge0$ is allowed. An \emph{extended formulation} is a finite system of linear inequalities and equations in $p,r$ and auxiliary real variables whose projection onto $(p,r)$ equals $\hypo_Q$~\cite{yann}. Its size is the number of inequalities. Write $\xc$ for the minimum size, allowing arbitrary coefficients.

\begin{theorem}\label{thm:xc}
Under the hypotheses of Theorem~\ref{thm:main}, if $Q$ satisfies all three conditions, $\hypo_Q$ has a polynomial-size extended formulation constructible in polynomial time. For each query failing the test, there is a family of instances of size polynomial in $n$ requiring $2^{\Omega(n/\log n)}$ inequalities, where $n$ is the number of vertices of the input graphs in the reduction. The instances use only single and pair selections. The lower bound also holds for any linear system whose projection is required to agree with~\eqref{eq:hypo} only at strictly positive consistent prices.
\end{theorem}

\subsection{An explicit system for paths}

\begin{proof}[Proof of the upper bound]
Impose $p\ge0$ and $r\ge0$ throughout. For each feasible choice $J$ of whole-table purchases in Section~\ref{sec:cut}, create a separate nonnegative $s$--$t$ flow. Impose conservation at the internal vertices. For a test arc $e$ with a list of offers representing it, use one inequality per offer,
\[
                 0\le f_e,\qquad f_e\le p_v\quad
                   \text{for each offer }v\text{ on }e .
\]
This enforces the minimum price without choosing a representative in advance. Omit upper bounds for unavailable tests and infinite arcs. Give prepaid cell and singleton arcs zero flow. For each $i\in J$ introduce $a_i\ge0$ bounded above by the price of every whole-table view of $i$. Impose
\begin{equation}\label{eq:flow}
          r\le\sum_{e\text{ leaving }s}f_e+\sum_{i\in J}a_i .
\end{equation}

For fixed $p$, the maximum prepaid contribution is the sum of the least whole-table prices. Every flow is bounded by each finite cut. If a finite cut exists, replacing infinite capacities by a number larger than the sum of the finite capacities preserves the minimum cut, so max-flow min-cut attains that value with a feasible flow. If no finite cut exists, there is an $s$--$t$ path consisting entirely of unbounded arcs. Otherwise the vertices reachable by unbounded arcs would define a finite cut. Sending any required finite amount along the path satisfies~\eqref{eq:flow}. Thus the linear system for $J$ accepts precisely the lower bounds on its branch price. Conjoin the systems for all $J$, sharing only $p,r$. This enforces the lower bound on the minimum over $J$.

For a true Boolean component, create separate variables for each true witness $\theta$ and require
\[
 a_{\theta,f}\ge0,\qquad
 a_{\theta,f}\le p_v\quad(v\in L(f)),\qquad
 r\le\sum_{f\in A_\theta}a_{\theta,f}.
\]
The first two constraints apply to every $f\in A_\theta$. An empty list leaves the respective variable unbounded, as required by~\eqref{eq:bool}. A ground atom with possible fact $f$ uses $r\le p_v$ for each $v\in L(f)$. For a constant answer impose $r=0$.

When the query answer is empty, impose the bound $r$ on every empty component. For a nonempty answer, impose a bound $r_i\ge0$ on component $i$ and require $r\le\sum_i r_i$. If all component prices are finite, one may take each $r_i$ equal to the corresponding component price. If a component price is infinite, its own bound can supply any desired finite amount. These systems implement~\eqref{eq:product}. The numbers of branches, valuations, vertices, arcs and offer incidences are polynomial in the input size for fixed $Q$.
\end{proof}

\subsection{Recovering a vertex cover price function}

\begin{proof}[Proof of the lower bound]
G\"o\"os, Jain and Watson~\cite[Theorem~1.1]{gjw} give a family of $n$-vertex graphs $G$ for which the independent set polytope
\[
 \stable(G)=\operatorname{conv}\{\ind_I:I\subseteq V\text{ independent}\}
\]
has extension complexity $2^{\Omega(n/\log n)}$. Here $\ind_I$ denotes the incidence vector of $I$. Apply the appropriate construction of Section~\ref{sec:hard}, omitting any isolated vertices in the construction but retaining their coordinates in $w$. Isolates do not affect the minimum cover weight.

Let $w\in\R^V_{\ge0}$. Use price $w_v$ for each original vertex view, $\sum_{v\in V}w_v$ for each internal view, and zero for the free views. Denote this linear map by $w\mapsto p(w)$. Lemma~\ref{lem:cons} gives consistency, and~\eqref{eq:transfer} gives
\begin{equation}\label{eq:slice}
       P_Q(p(w))=jq\sum_{v\in V}w_v+\tau_G(w).
\end{equation}

\emph{Why strictly positive prices suffice.}
Let $L$ be the projection of any proposed linear system that is correct on strictly positive consistent prices. The projection is a closed convex polyhedron. For every $\varepsilon>0$, the vector $p(w)+\varepsilon\ind$ is strictly positive and consistent, where $\ind$ has all entries one. Indeed, any cover of a listed footprint contains at least one view by Lemma~\ref{lem:cons}. Its cost increases by at least $\varepsilon$, the increase in the price it must cover. Buying all vertex views together with the free views gives a support, so $P_Q$ is a finite minimum of linear functions and is continuous and coordinatewise nondecreasing.

If $0\le r\le P_Q(p(w))$, then $(p(w)+\varepsilon\ind,r)\in L$ for every $\varepsilon>0$. Closedness implies $(p(w),r)\in L$. Conversely, if $(p(w),r)\in L$, combine it with $(p(w)+\ind,0)\in L$. Convexity and correctness at strictly positive prices give
\[
             0\le(1-\varepsilon)r\le P_Q(p(w)+\varepsilon\ind)
                   \qquad(0<\varepsilon<1).
\]
Letting $\varepsilon$ decrease to zero proves $0\le r\le P_Q(p(w))$. Thus the system is exact on the entire family~\eqref{eq:slice}.

\emph{From cover costs to independent sets.}
If the proposed system has $s$ inequalities, add $w\ge0$, $t\ge0$ and the equations
\[
          p=p(w),\qquad r=jq\sum_{v\in V}w_v+t .
\]
By~\eqref{eq:slice} this gives a formulation with at most $s+n+1$ inequalities for
\[
             K_G=\{(w,t):w\ge0,\ 0\le t\le\tau_G(w)\}.
\]
For any $y\in\R^V$ we claim
\begin{equation}\label{eq:dual}
 y\in\stable(G)
 \quad\Longleftrightarrow\quad
 y\ge0\ \text{and}\ (y-\ind)^\top w+t\le0
                     \ \text{for all }(w,t)\in K_G .
\end{equation}
At fixed $w\ge0$ the strongest inequality is for $t=\tau_G(w)$. The complement of a cover is an independent set and conversely. Hence the inequality reads
\[
                y^\top w\le\ind^\top w-\tau_G(w)
                     =\max_{I\text{ independent}}\sum_{v\in I}w_v .
\]
Every convex combination of incidence vectors satisfies it. If a nonnegative $y$ is outside the polytope, strict separation gives a linear functional whose value at $y$ exceeds the maximum over independent sets. Replace its negative coefficients by zero. The value at $y$ cannot decrease. The maximum over independent sets is unchanged because removing all negative-weight vertices preserves independence. The resulting nonnegative functional contradicts the displayed bound, proving~\eqref{eq:dual}.

For the inequality count, write the system for $K_G$ as $Az\le d$, $Cz=e$ in variables $z=(w,t,u)$, with $u$ containing all auxiliary variables. The system is nonempty since $(0,0)\in K_G$. For fixed $y$, the universal inequality of~\eqref{eq:dual} says that the maximum of $(y-\ind,1,0)^\top z$ is at most zero. By linear programming duality this holds exactly when there exist $\lambda\ge0$ and unrestricted $\mu$ satisfying
\[
           A^\top\lambda+C^\top\mu=(y-\ind,1,0),\qquad
           d^\top\lambda+e^\top\mu\le0.
\]
Weak duality gives the inequality from these multipliers. In the reverse direction the objective is bounded above and the feasible set nonempty, so strong duality supplies the multipliers. Counting the inequalities on $\lambda$, the $n$ inequalities $y\ge0$ and the objective bound yields
\[
                  \xc(\stable(G))\le (s+n+1)+n+1 .
\]
The cited lower bound now forces $s\ge 2^{\Omega(n/\log n)}$. The graphs have bounded degree~\cite[Section~1.1]{gjw}, hence $q=O(n)$. Each column has $O(n)$ values. In the mixed and three-variable reductions, at most three variables have nonsingleton domains. In the star and cycle reductions, every atom has at most two variables, since we choose these cases only after excluding larger atoms. Thus at most $O_Q(n^3)$ relevant facts and $O_Q(n^2)$ offers need be listed. With $O(\log n)$ bits per value the unpriced instance has length $N=O_Q(n^3\log n)$. In particular, the inequality count is superpolynomial in $N$.
\end{proof}

For example, if a seller wants a particular support $B$ to be cheapest, substitution of $r=\sum_{v\in B}p_v$ into~\eqref{eq:hypo} enforces that requirement. Separate systems may share prices across several such demands. The size bound concerns a system valid as prices vary. An integer program such as the one in QueryMarket~\cite{market} can instead use discrete variables to select a support.

\section{The number of paid views as parameter}\label{sec:param}

Now let every view be free or cost one. The parameter $k$ is the number of paid views the buyer can afford. Free views can always be included. A problem is fixed-parameter tractable if it has an algorithm running in time $f(k)N^{O(1)}$, where $N$ is the input length and the exponent is independent of $k$.

\begin{theorem}\label{thm:param}
Fix a self-join-free conjunctive query over relations of positive arity. For every $b\ge1$ and prices in $\{0,1\}$, $\Price_b(Q)$ parameterized by $k$ is fixed-parameter tractable when each component is full or Boolean. It is $\WW$-complete when some component is mixed.
\end{theorem}
\begin{proof}
A fact of arity $a$ fixes the values of any specified set of positions. Hence for a given nonempty set of positions there is at most one view on that set observing the fact. In particular $|L(f)|\le 2^a-1$. For a valuation the union of the lists of its required facts has size at most
\[
                  d_Q=\max\left\{1,\sum_{i=1}^m
                          (2^{\operatorname{arity}(R_i)}-1)\right\}.
\]
This is a constant for fixed $Q$.

\emph{Full and Boolean components.}
For a full component, each true valuation gives one clause per required fact, asking for a view in $L(f)$. Each false valuation gives one clause asking for a view in $\bigcup_{f\in N_\theta}L(f)$. For a false Boolean component only the latter clauses occur. These assertions follow from~\eqref{eq:pos}--\eqref{eq:neg}. Each clause has at most $d_Q$ views.

Delete all clauses met by free purchases. If none remain, accept. Reject a remaining empty clause, or any unsatisfied clause at budget zero. Otherwise select a remaining clause and try purchasing each of its views in turn. In each branch delete the clauses met by that view and decrease the budget by one. Every solution contains a choice from the selected clause, so induction on the budget proves correctness. The tree has at most $(k+1)d_Q^k$ nodes, each requiring polynomial time. For true Boolean components use~\eqref{eq:bool}. Trying budgets up to $k$ gives each required component price truncated at $k+1$. Combining the truncated prices by~\eqref{eq:product} preserves the comparison with $k$.

\emph{Membership for arbitrary projections.}
We use the characterization of $\WW$ by weighted satisfiability of bounded-depth circuits of weft at most two~\cite[Definition~3.3]{dt}. Weft counts the maximum number of gates of unbounded fan-in on any input-to-output path. Weighted satisfiability asks for an assignment with exactly the specified number of true inputs.

Use a variable $X_v$ for each paid view, and put $X_v=1$ for each free view. The gate $Z_f=\bigvee_{v\in L(f)}X_v$ tests observation of $f$. Empty disjunctions are false and empty conjunctions true. The circuit for the two requirements is
\[
 \left(\bigwedge_{a\in Q(D)}
    \ \bigvee_{\substack{\theta:\,h_\theta=a\\N_\theta=\varnothing}}
          \ \bigwedge_{f\in A_\theta} Z_f\right)
 \ \land\
 \left(\bigwedge_{\theta:\,h_\theta\notin Q(D)}
          \ \bigvee_{f\in N_\theta} Z_f\right).
\]
Merge the two outer conjunctions and the final AND into one gate. Besides that gate, only the disjunction over witnesses for an output can have unbounded fan-in. Replace each bounded gate by a binary tree of depth bounded in terms of $Q$. The resulting polynomial-size circuit has constant depth and weft at most two. Cap $k$ at the number of paid views and add $k$ unconstrained input bits. A solution using at most $k$ views extends to weight exactly $k$ by setting the necessary number of these bits. Conversely any satisfying assignment of weight $k$ buys at most $k$ views.

\emph{Hardness.}
Set Cover parameterized by the number of chosen sets is $\WW$-complete~\cite[Theorem~8(2)]{grohe}. Delete empty sets. For a nonempty universe covered by the family, give each slice in~\eqref{eq:set} price one and the other relations their free observations. The budget remains $k$. An empty universe or an element outside the union can be handled directly by fixed yes- or no-instances. For example, use the one-element, one-set construction with its single priced slice and budgets one and zero respectively. The reduction uses only single-attribute selections and therefore works for every $b\ge1$.
\end{proof}

In particular, the two-table intersection from the introduction is fixed-parameter tractable in the budget despite its classical hardness. The projection $Q(x)=\exists y\,R(x,y)$ realizes Set Cover with one output per element and one column per set. Buying a single column can supply witnesses for many outputs.

\section{Consistency of a posted menu}\label{sec:menu}

A seller may want to check a price list before any buyer submits a query. By Lemma~\ref{lem:sand}, a listed selection can be obtained more cheaply precisely when its entire footprint has a cheaper cover. The actual database is irrelevant to this decision. For single-attribute selections, Koutris et al.~\cite[Proposition~5.5]{pricing} give a polynomial test. For example, to cover a nonempty slice without using the slice itself, one must buy every slice of some other position. Otherwise a choice of one uncovered value in each other column yields an uncovered tuple. Allowing pairs changes the answer at arity four.

\begin{theorem}\label{thm:menu}
Fix an arity bound $a$ and a selection bound $b\ge2$. Consistency is decidable in polynomial time for $a\le3$ and is $\coNP$-complete for $a\ge4$. Hardness holds for one relation of arity four with strictly positive integer prices and a complete menu of all selections fixing between one and $\min(b,4)$ positions.
\end{theorem}
\begin{proof}
A certificate of inconsistency names one listed view and a cheaper collection of views covering its footprint. Fixed arity permits explicit enumeration of all potential facts, so this certificate can be verified in polynomial time.

For $a\le3$, any listed view fixes at least one position and leaves at most two positions free. Its result is equivalent to the answer of a full one-atom query with a constant in every fixed position and a distinct output variable in every remaining position. Dropping the fixed fields is reversible because their values are known. Theorem~\ref{thm:main} computes the price of this query. There are constantly many patterns of positions, and the constant values can be substituted from the target selection. Compute this minimum for every listed view and compare with its posted price. Empty footprints have price zero.

For hardness take the tripartite graph $H=G_1$ and its enlargement $J$ with parts $X,Y,Z$ from Section~\ref{sec:wide}. Use the four columns $\{0,1\},X,Y,Z$ of one relation, whose actual table may be empty. Let $T$ be the selection fixing the first position to zero. Mark exactly the potential facts
\[
                  (0,x,y,z)\quad\text{such that }\{x,y,z\}
                       \text{ is a triangle of }J .
\]
Every mark corresponds to one edge of $H$ by~\eqref{eq:tri}. Offer every allowed selection. Let $f_0$ be the number of selections missing all marks and set $L=f_0+1$. For the original Vertex Cover budget $k\ge0$, use prices
\[
 p_v=
 \begin{cases}
 1,& F_v\text{ contains no mark},\\
 L,& F_v\text{ contains a mark and }v\ne T,\\
 L(q+k)+f_0+1,& v=T .
 \end{cases}
\]
All footprints are nonempty, $q\ge1$, and the slice with first position one misses the marks, so $L\ge2$. A view costing one cannot be undercut. To cover any mark one must spend at least $L$, which protects every price-$L$ view. Thus only $T$ can have a cheaper cover.

Every unmarked tuple of $T$ contains a nonedge of $J$ among its last three coordinates. The selection fixing that pair misses all marks and costs one. Consequently the $f_0$ cheap views cover every unmarked tuple of $T$. If $\tau(G)\le k$, Lemma~\ref{lem:sub} gives a cover of $H$ of size at most $q+k$. The corresponding single-position vertex views meet every mark, so $T$ can be covered at cost at most $L(q+k)+f_0<p_T$.

Conversely, a cheaper cover omits $T$ and contains at most $q+k$ views of price $L$, since $p_T=L(q+k+1)$. Each such view fixes a value in at least one of the last three positions. The only selection meeting a mark and fixing just the first position is $T$. Choose one fixed value from the last three positions. Every mark covered by this view contains that vertex of $J$. If it belongs to $H$, keep it. If it is $d_f$, replace it by either endpoint of $f$, since $d_f$ occurs in just the triangle for $f$. These choices give a vertex cover of $H$ with at most $q+k$ vertices. Lemma~\ref{lem:sub} implies $\tau(G)\le k$.

All selections can be listed in polynomial time at arity four. The construction works for every $b\ge2$, since the forward implication needs at most two selected positions and the reverse implication also accounts for views fixing three or four. We have reduced Vertex Cover to inconsistency, proving the claim.
\end{proof}

\section{Conclusion}

For the two queries in the introduction, one extra atom changes the price problem from a minimum cut to a problem that encodes Vertex Cover. The same distinction holds along paths and cycles. On a path each remaining view has a single test arc once whole-table purchases are fixed. On a cycle the choice of which absence to observe can encode a graph edge.

A self-join can make one view pay for tests in several layers. Charging each occurrence separately can overestimate the price. Merging the corresponding vertices can splice a prefix of one layer to a suffix of another. How can one account for shared purchases while preserving the valuations represented by paths?

\section*{Use of generative AI}
GPT-6.3 Astra provided the proof. The author revised and formalized it.


\clearpage
\begin{thebibliography}{10}

\bibitem{bbcp16}
Michael Benedikt, Pierre Bourhis, Balder ten Cate, and Gabriele Puppis.
\newblock Querying visible and invisible information.
\newblock In {\em 31st Symposium on Logic in Computer Science ({LICS})}, pages
  297--306. ACM, 2016.
\newblock \href {https://doi.org/10.1145/2933575.2935306}
  {\path{doi:10.1145/2933575.2935306}}.

\bibitem{cglv00}
Diego Calvanese, Giuseppe De~Giacomo, Maurizio Lenzerini, and Moshe~Y. Vardi.
\newblock View-based query processing and constraint satisfaction.
\newblock In {\em 15th Symposium on Logic in Computer Science ({LICS})}, pages
  361--371. IEEE Computer Society, 2000.
\newblock \href {https://doi.org/10.1109/LICS.2000.855784}
  {\path{doi:10.1109/LICS.2000.855784}}.

\bibitem{cm14}
Hubie Chen and Moritz M{\"u}ller.
\newblock One hierarchy spawns another: Graph deconstructions and the
  complexity classification of conjunctive queries.
\newblock In {\em Computer Science Logic and Logic in Computer Science
  ({CSL-LICS})}, pages 32:1--32:10. ACM, 2014.
\newblock \href {https://doi.org/10.1145/2603088.2603107}
  {\path{doi:10.1145/2603088.2603107}}.

\bibitem{deep}
Shaleen Deep and Paraschos Koutris.
\newblock The design of arbitrage-free data pricing schemes.
\newblock In {\em 20th International Conference on Database Theory ({ICDT}
  2017)}, volume~68 of {\em {LIPIcs}}, pages 12:1--12:18, 2017.
\newblock \href {https://doi.org/10.4230/LIPIcs.ICDT.2017.12}
  {\path{doi:10.4230/LIPIcs.ICDT.2017.12}}.

\bibitem{dt}
Rodney~G. Downey and Dimitrios~M. Thilikos.
\newblock Confronting intractability via parameters.
\newblock {\em Computer Science Review}, 5(4):279--317, 2011.
\newblock \href {https://doi.org/10.1016/j.cosrev.2011.09.002}
  {\path{doi:10.1016/j.cosrev.2011.09.002}}.

\bibitem{ek}
Jack Edmonds and Richard~M. Karp.
\newblock Theoretical improvements in algorithmic efficiency for network flow
  problems.
\newblock {\em Journal of the {ACM}}, 19(2):248--264, 1972.
\newblock \href {https://doi.org/10.1145/321694.321699}
  {\path{doi:10.1145/321694.321699}}.

\bibitem{resilience}
Cibele Freire, Wolfgang Gatterbauer, Neil Immerman, and Alexandra Meliou.
\newblock The complexity of resilience and responsibility for self-join-free
  conjunctive queries.
\newblock {\em Proceedings of the {VLDB} Endowment}, 9(3):180--191, 2015.
\newblock \href {https://doi.org/10.14778/2850583.2850592}
  {\path{doi:10.14778/2850583.2850592}}.

\bibitem{gmo18}
Grzegorz G{\l}uch, Jerzy Marcinkowski, and Piotr Ostropolski-Nalewaja.
\newblock Can one escape red chains? {R}egular path queries determinacy is
  undecidable.
\newblock In {\em 33rd Symposium on Logic in Computer Science ({LICS})}, pages
  492--501. ACM, 2018.
\newblock \href {https://doi.org/10.1145/3209108.3209120}
  {\path{doi:10.1145/3209108.3209120}}.

\bibitem{gm15}
Tomasz Gogacz and Jerzy Marcinkowski.
\newblock The hunt for a red spider: Conjunctive query determinacy is
  undecidable.
\newblock In {\em 30th Symposium on Logic in Computer Science ({LICS})}, pages
  281--292. IEEE Computer Society, 2015.
\newblock \href {https://doi.org/10.1109/LICS.2015.35}
  {\path{doi:10.1109/LICS.2015.35}}.

\bibitem{gm16}
Tomasz Gogacz and Jerzy Marcinkowski.
\newblock Red spider meets a rainworm: Conjunctive query finite determinacy is
  undecidable.
\newblock In {\em 35th {ACM} Symposium on Principles of Database Systems
  ({PODS})}, pages 121--134. ACM, 2016.
\newblock \href {https://doi.org/10.1145/2902251.2902288}
  {\path{doi:10.1145/2902251.2902288}}.

\bibitem{gjw}
Mika G{\"o}{\"o}s, Rahul Jain, and Thomas Watson.
\newblock Extension complexity of independent set polytopes.
\newblock {\em SIAM Journal on Computing}, 47(1):241--269, 2018.
\newblock \href {https://doi.org/10.1137/16M109884X}
  {\path{doi:10.1137/16M109884X}}.

\bibitem{grohe}
Martin Grohe.
\newblock Parameterized complexity for the database theorist.
\newblock {\em SIGMOD Record}, 31(4):86--96, 2002.
\newblock \href {https://doi.org/10.1145/637411.637428}
  {\path{doi:10.1145/637411.637428}}.

\bibitem{karp}
Richard~M. Karp.
\newblock Reducibility among combinatorial problems.
\newblock In Raymond~E. Miller and James~W. Thatcher, editors, {\em Complexity
  of Computer Computations}, pages 85--103. Plenum Press, 1972.
\newblock \href {https://doi.org/10.1007/978-1-4684-2001-2_9}
  {\path{doi:10.1007/978-1-4684-2001-2_9}}.

\bibitem{pods}
Paraschos Koutris, Prasang Upadhyaya, Magdalena Balazinska, Bill Howe, and Dan
  Suciu.
\newblock Query-based data pricing.
\newblock In {\em Proceedings of the 31st ACM Symposium on Principles of
  Database Systems}, pages 167--178. ACM, 2012.
\newblock \href {https://doi.org/10.1145/2213556.2213582}
  {\path{doi:10.1145/2213556.2213582}}.

\bibitem{market}
Paraschos Koutris, Prasang Upadhyaya, Magdalena Balazinska, Bill Howe, and Dan
  Suciu.
\newblock Toward practical query pricing with {QueryMarket}.
\newblock In {\em Proceedings of the {ACM SIGMOD} International Conference on
  Management of Data}, pages 613--624. ACM, 2013.
\newblock \href {https://doi.org/10.1145/2463676.2465335}
  {\path{doi:10.1145/2463676.2465335}}.

\bibitem{pricing}
Paraschos Koutris, Prasang Upadhyaya, Magdalena Balazinska, Bill Howe, and Dan
  Suciu.
\newblock Query-based data pricing.
\newblock {\em Journal of the {ACM}}, 62(5):43:1--43:44, 2015.
\newblock \href {https://doi.org/10.1145/2770870} {\path{doi:10.1145/2770870}}.

\bibitem{nash}
Alan Nash, Luc Segoufin, and Victor Vianu.
\newblock Views and queries: Determinacy and rewriting.
\newblock {\em ACM Transactions on Database Systems}, 35(3):21:1--21:41, 2010.
\newblock \href {https://doi.org/10.1145/1806907.1806913}
  {\path{doi:10.1145/1806907.1806913}}.

\bibitem{sg}
Vasilis Syrgkanis and Johannes Gehrke.
\newblock Pricing queries (approximately) optimally.
\newblock Preprint, 2015.
\newblock URL: \url{https://arxiv.org/abs/1508.05347v3}.

\bibitem{wu}
Yihang Wu, Zhengyu Jin, Yicheng Fu, Jinfei Liu, and Kui Ren.
\newblock Arbitrage-free data pricing.
\newblock Preprint, 2026.
\newblock URL: \url{https://arxiv.org/abs/2606.10451}.

\bibitem{yann}
Mihalis Yannakakis.
\newblock Expressing combinatorial optimization problems by linear programs.
\newblock {\em Journal of Computer and System Sciences}, 43(3):441--466, 1991.
\newblock \href {https://doi.org/10.1016/0022-0000(91)90024-Y}
  {\path{doi:10.1016/0022-0000(91)90024-Y}}.

\end{thebibliography}
\end{document}